\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Sharp probabilities of improvement, harm and agreement for arbitrary real outcomes},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\R}{\mathbb{R}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Improvement and harm for real outcomes]{Sharp probabilities of improvement, harm and agreement for arbitrary real outcomes}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
We determine which pairs of strict win and loss probabilities are attained by a coupling of two real laws. The criterion allows lower and upper bounds on the diagonal measure. In addition to distribution function inequalities, diffuse mass on a tight contact set must be assigned to the diagonal. This condition distinguishes a limiting bound from an attainable one. After diagonal subtraction a single cyclic quantile shift constructs a witness.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Attainment with arbitrary atoms and continuous components & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & All diagonal constraints eliminated by a measure comparison & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & A joint region with all diagonal cells prescribed & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Elimination of diagonal cells by a scalar capacity test & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
Two treatments may produce the same outcome histogram even if very few individuals keep their category. Bounds on a single comparison \cite{l} and on the difference of two comparisons \cite{z} address distinct summaries. Our joint region allows partial knowledge of unchanged outcomes, even for mixed real distributions.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \i in {0,1,2,3}{
 \fill[sea!15] (2.1*\i,1.35) rectangle ++(2.05,.65);
 \node at (2.1*\i+1,1.68){$X=\the\numexpr\i+1\relax$};
 \pgfmathtruncatemacro{\j}{mod(\i+1,4)+1}
 \fill[rust!14] (2.1*\i,0) rectangle ++(2.05,.65);
 \node at (2.1*\i+1,.33){$Y=\j$};
 \draw[flow] (2.1*\i+1,1.34)--++(0,-.66);}
\draw[decorate,decoration={brace,amplitude=4pt},sea] (0,2.13)--(6.25,2.13) node[midway,above=5pt]{$w=3/4$};
\draw[hot] (6.26,-.14) rectangle (8.49,2.1);
\node[right,rust] at (8.6,1){wrap};
\end{tikzpicture}
\caption{With $w$ the probability of a strict increase, and four equal categories with zero agreement, a shift by one cell gives three wins per loss. The last cell wraps to the first. For unequal masses the cut can pass through a cell.}\label{fig:key}
\end{figure}
\endgroup
\section{A rotation with no residual ties}
Let $X,Y$ take values $1,\ldots,n$ with masses $p_i,q_i$, and distribution functions $P_i,Q_i$, starting at $P_0=Q_0=0$. Set $w=\Pr(X<Y)$, $l=\Pr(X>Y)$ and $d_i=\Pr(X=Y=i)$. Think of higher outcomes as preferable. The marginals are inputs, with no sampling assertion.

Put $D=\sum_i d_i$, $r=1-D$ and define
\[
 A=\max_i(Q_i-P_{i-1}-d_i),\qquad
 B=\max_i(P_i-Q_{i-1}-d_i).
\]
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
A tuple $(w,l,d)$ of win, loss and cellwise agreement probabilities occurs precisely when
\[
 0\le d_i\le\min(p_i,q_i),\quad w+l=r,\quad l\ge A,\quad w\ge B.
\]
Each feasible tuple has a witness supported on at most $3n$ cells.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Subtract the diagonal masses. Denote the residual cumulative sums by $P'_i,Q'_i$. In the residual table the event $Y\le i$ outside $X<i$ forces a loss. Its mass is at least $Q'_i-P'_{i-1}=Q_i-P_{i-1}-d_i$. Interchange the coordinates for wins. Both maxima are nonnegative by taking $i=1$.

If $r=0$ there is nothing to couple. On $[0,r)$ with Lebesgue mass take $X$ from the left-closed quantile intervals of $P'$ at $u$, and $Y$ from those of $Q'$ at $(u+l)\bmod r$. When $X=i$ and $u<w$,
\[
 u+l\ge P'_{i-1}+l\ge Q'_i ,
\]
giving $Y>i$. When $u\ge w$ the second coordinate is $u-w<P'_i-w\le Q'_{i-1}$, giving $Y<i$. This realizes each split directly. The two partitions together have at most $2n$ circular breakpoints. Restoring the diagonal adds at most $n$ cells, giving the bound $3n$.
\end{proof}

\section{Unreported agreement cells}
Suppose $0\le a_i\le d_i\le b_i\le\min(p_i,q_i)$. For proposed $w,l\ge0$ put
\[
 c_i=\max\{a_i,Q_i-P_{i-1}-l,P_i-Q_{i-1}-w\}.
\]
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
The pair is attainable if and only if
\[
 c_i\le b_i\quad(\text{all }i),\qquad
 \sum_i c_i\le 1-w-l\le\sum_i b_i .
\]
For fixed $D$ the interval of possible $w$ can be computed in $O(n\log n)$ operations.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Theorem A requires precisely $c_i\le d_i\le b_i$ and the stated total. Start at the lower bounds and distribute the remaining amount up to the capacities. For fixed $D$, substitute $l=1-D-w$. The individual constraints cut out an interval. Each $c_i$ is the maximum of three affine functions of slopes $0,1,-1$, with at most two breakpoints. Sort the breakpoints and sweep the sum, updating its slope at each break. Its sublevel set is an interval by convexity.
\end{proof}

For uniform marginals, zero diagonal and $n\ge2$, the region is $1/n\le w\le1-1/n$. For four categories with $d_1=1/4$ and no other ties the attainable interval becomes $1/4\le w\le1/2$.

\section{The obstruction at a diffuse contact}
For the related attainability problem for one distributional inequality see Zhang and Richardson \cite{zr}. We require both strict directions and a common diagonal measure. Let $\mu,\nu$ now be arbitrary Borel probability measures on $\R$, with distribution functions $P,Q$. A diagonal measure $d$ prescribes $\Pr(X=Y\in E)=d(E)$. Assume $0\le d\le\mu,\nu$. Write $\alpha=\mu-d$, $\beta=\nu-d$, of common mass $r$. Their distribution functions are $F,G$. Take $w,l\ge0$ with $w+l=r$, in the same win and loss convention as before. Remove the at most countable set $J$ of all atoms of either original law when defining
\[
 E_l=\{x\notin J:Q(x)-P(x)=l\},\qquad
 E_w=\{x\notin J:P(x)-Q(x)=w\}.
\]

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
A coupling realizing $(w,l,d)$ exists if and only if for every real $x$
\[
 G(x)-F(x-)\le l,\qquad F(x)-G(x-)\le w,
\]
and $\alpha(E_l)=\beta(E_w)=0$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Work with the off-diagonal measure only. The cut bounds follow as for finite categories. At $x\in E_l$ the difference
\[
 G(x)-F(x)=\Pr(Y\le x<X)-\Pr(X\le x<Y)
\]
equals the entire loss mass. Thus almost every loss crosses this cut and almost no win crosses it. These statements hold simultaneously on a countable dense subset of $E_l$ containing its isolated points, by countable additivity.

Except for a countable set, every point of $E_l$ is approached from the right by these cuts. Indeed the nonempty right gaps at right-isolated points have disjoint interiors after shortening and each contains a rational. At such an accumulation point $X$, a strict win would cross some cut and a strict loss would fail to cross some larger cut. Both alternatives are excluded off a null set. There is no residual tie. Since $E_l$ contains no atoms, $\alpha(E_l)=0$. Interchanging the laws proves the other condition.

Conversely suppose $r>0$. With Lebesgue mass on $(0,r)$ take the left generalized quantiles of $F,G$ at $u$ and $v=(u+l)\bmod r$ respectively, ignoring endpoints. Write $x=F^{-1}(u)$, so $F(x-)\le u\le F(x)$. For $u<w$,
\[
 v=u+l\ge F(x-)+l\ge G(x).
\]
Strict inequality implies $Y>x$. Equality requires $u=F(x-)$ and a tight cut. On $J$ this concerns countably many $u$. Elsewhere it requires $x\in E_l$, excluded by hypothesis. On the wrapped part interchange the roles of the two measures. The inverse rotation adds $w$ without wrapping for $0<v<l$, so $X>Y$ there almost surely. Add back $d$. For $r=0$ only the diagonal is needed.
\end{proof}

For equal atomless uniform laws and no ties every $0<w<1$ occurs, but neither endpoint occurs. At $w=1$ the loss contact set carries the entire first marginal.

\section{Eliminating the diagonal}
For finite measures use $\vee,\wedge$ for the maximum and minimum of densities relative to a common dominating measure. Let $0\le a\le b\le\mu\wedge\nu$ be prescribed lower and upper bounds on $d$. Define
\[
 c_x=\max\{0,Q(x)-P(x-)-l,P(x)-Q(x-)-w\}\quad (x\in J)
\]
and the obligatory measure
\[
 H=a\vee(\mu|_{E_l})\vee(\nu|_{E_w})\vee \sum_{x\in J} c_x\delta_x.
\]

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
For $w,l\ge0$ feasibility is equivalent to
\[
 -w\le Q(x)-P(x)\le l\quad(x\notin J),\qquad
 H\le b,\qquad H(\R)\le1-w-l\le b(\R).
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
At atoms the residual inequalities subtract just $d(\{x\})$ from the original differences. Off the atoms subtraction cancels. The zero residual mass conditions say that $d$ must dominate the two displayed restrictions. Thus the full requirement is $H\le d\le b$ with total $1-w-l$. A convex combination of the two endpoints realizes any allowed total, and Theorem C gives the coupling.
\end{proof}
\Needspace{6\baselineskip}\section{Questions}
Which finite-dimensional enlargement of these contact conditions characterizes improvement by more than one threshold and harm by more than a different threshold, together with an independently specified tie rate? What is the joint attainable region of all three pairwise strict comparisons for three atomless marginals?
zr|Z. Zhang and T. S. Richardson, \emph{Bounds on the distribution of a sum of two random variables}, \href{https://arxiv.org/abs/2405.08806}{arXiv:2405.08806}.
\section*{The information cost of near-strict order}
Theorem~\ref{thm:C} detects a diffuse obstruction at a contact of two
distribution functions. Consider the cost of approaching such contacts
on several comparisons at different rates. For the entropy problem
with a prescribed total order see \emph{Maximum entropy distribution
of order statistics with given marginals}, arXiv:1509.02019.

Let $G$ be a directed acyclic graph on $k$ vertices. Let $\mu_i$ have
densities bounded above and away from zero on $[0,1]$, with quantiles
$u_i\le u_j$ along each arrow $i\to j$. Give each arrow an exponent
$a_{ij}>0$. Let $I(\varepsilon)$ be the infimum of relative entropy
with respect to $\bigotimes_i\mu_i$ over couplings satisfying
$\Pr(X_i\ge X_j)\le\varepsilon^{a_{ij}}$ on every arrow.
At rank $t$, retain only arrows with $u_i(t)=u_j(t)$. Also insert
the reverse of each retained arrow with $a_{ij}\ge s$. Write $c(t,s)$
for the number of strongly connected components, counting isolated
vertices. A tight comparison across a chain could force its intermediate
variables into the same narrow interval, even at a scale finer than
their own error budgets.

\begin{slateconjecture}
For every such graph and family of marginals, with entropy in nats,
\[
 \lim_{\varepsilon\downarrow0}
 \frac{I(\varepsilon)}{\log(1/\varepsilon)}
 =\int_0^1\int_0^\infty (k-c(t,s))\,ds\,dt .
\]
\end{slateconjecture}

\begin{slatequestion}
For piecewise affine quantiles, does subtracting the displayed
coefficient times $\log(1/\varepsilon)$ leave a finite limit?
What variational formula describes the limit when the strongly
connected components split at several scales?
\end{slatequestion}

\begin{slatequestion}
Drop the ordering of the quantiles and put
$\ell_{ij}=\sup_x(F_j(x)-F_i(x))$, where $F_i$ is the distribution
function of $\mu_i$. For rational piecewise affine quantiles as above,
can one decide in polynomial time whether a sequence of couplings
makes $\Pr(X_i\ge X_j)\to\ell_{ij}$ simultaneously on every arrow,
or is this already NP-hard for acyclic graphs?
\end{slatequestion}


\begin{thebibliography}{10}
\bibitem{l} J. Lu, P. Ding and T. Dasgupta, \emph{Treatment effects on ordinal outcomes: causal estimands and sharp bounds}, \href{https://arxiv.org/abs/1507.01542}{arXiv:1507.01542}.
\bibitem{z} J. Lu, Y. Zhang and P. Ding, \emph{Sharp bounds on the relative treatment effect for ordinal outcomes}, \href{https://arxiv.org/abs/1907.10287}{arXiv:1907.10287}.
\end{thebibliography}
\end{document}